\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{mathtools,amssymb}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
  urlcolor=blue!45!black,pdftitle={Expansive sequences in topological groups and a countable Boolean counterexample},pdfauthor={Yuankai Guo}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\F}{\mathcal F}
\newcommand{\U}{\mathcal U}
\newcommand{\fin}[1]{[#1]^{<\omega}}
\newcommand{\bg}[1]{B(#1)}
\newcommand{\neigh}{\mathcal N_e^*}

\title[Expansive sequences in topological groups]{Expansive sequences in topological groups\protect\\
and a countable Boolean counterexample}
\author{Yuankai Guo}
\email[Yuankai Guo]{guoyk6@alumni.sysu.edu.cn}
\date{January 3, 2027}

\begin{document}
\begin{abstract}
We give a negative answer to Protasov's Problem~21.107 in the Kourovka
Notebook. For any free ultrafilter on $\omega$, the Boolean group of
finite subsets of $\omega$ with the associated Mathias topology is
countable, Hausdorff and $\omega$-resolvable but admits no expansive
sequence. For an arbitrary free filter $\F$ on $\omega$, the group
with the Mathias topology of $\F$ admits an expansive sequence if and
only if $\F$ is meager. More generally, a nondiscrete Hausdorff group
admits an expansive sequence if and only if it is separable and its
punctured neighborhood filter at the identity is meager.
\end{abstract}
\maketitle

\section{Introduction}

Write $\omega=\{0,1,\ldots\}$. Following I.~V. Protasov
\cite[Problems~15.80 and~21.107]{KN}, we call a sequence
$(F_n)_{n\in\omega}$ of pairwise disjoint finite subsets of a
topological group $G$ \emph{expansive} if
for every nonempty open set $U\subseteq G$ there is an $m$ such that
\begin{equation}\label{eq:exp}
                       F_n\cap U\ne\varnothing\qquad(n\ge m).
\end{equation}
Taking $U=G$, we may discard the finitely many empty terms.

A space is \emph{$\omega$-resolvable} if it admits a partition
$(D_r)_{r\in\omega}$ into dense subsets. An expansive sequence gives
such a partition. Split $\omega$ into infinite sets $I_r$,
$r\in\omega$, and put $D_r=\bigcup_{n\in I_r}F_n$. By \eqref{eq:exp}
each $D_r$ is dense. Add any remaining points to $D_0$.

Protasov asked whether every $\omega$-resolvable topological group
admits an expansive sequence \cite[Problem~15.80, p.~97]{KN}.
S.~M. Corson's box product $\mathbb R^\omega$ is $\omega$-resolvable
and nonseparable. It admits no expansive sequence, since the union of
such a sequence is countable and dense. Protasov then asked the same
question for countable groups
\cite[Problem~21.107, p.~201]{KN}. We give a counterexample in ZFC.

\begin{theorem}\label{thm:main}
There exists a countably infinite Hausdorff Boolean group which is
$\omega$-resolvable and admits no expansive sequence. Its identity
has a neighborhood base consisting of open subgroups.
\end{theorem}

A countable dense set is \emph{groupable} if it has a
partition into nonempty finite sets satisfying \eqref{eq:exp}
\cite[p.~1249]{BBM}. Thus $G$ admits an expansive sequence if and
only if it has a groupable dense set. For countable $G$ this is
equivalent to groupability of $G$ itself, since we can distribute the
remaining points among the blocks, at most one per block
\cite[Proposition~73]{BBM}.

Our group consists of finite subsets of $\omega$, with a topology
determined by a free ultrafilter. Coloring the sets according to
their sizes gives a dense partition. Since the maximum map has
finite fibers, any expansive sequence would yield disjoint finite
blocks of integers meeting each member of the ultrafilter eventually.
The union of the even blocks and its complement then give a contradiction.

\section{The Boolean group}\label{sec:boolean}

For a set $A$, let $\fin{A}$ denote the set of its finite subsets.
A \emph{free filter} on an infinite set is a proper filter containing
all cofinite sets. Given a free filter $\F$ on $\omega$, consider the
countable Boolean group
\[
                   \bg{\F}=(\fin{\omega},\triangle)
                     \cong\bigoplus_{k\in\omega}\mathbb Z/2\mathbb Z.
\]
Here $s+t=s\triangle t$ is symmetric difference and $0=\varnothing$.
Give the identity the neighborhood base
\begin{equation}\label{eq:base}
                     H_A=\fin{A},\qquad A\in\F .
\end{equation}
This is the Mathias topology associated with $\F$
\cite[Section~5]{Sip}.

Each $H_A$ is a subgroup, and $H_A\cap H_C=H_{A\cap C}$. Hence the cosets
$s+H_A$ form a base. Addition maps $(s+H_A)\times(t+H_A)$ into
$(s+t)+H_A$, and inversion is the identity. For $s\ne t$ take any
$k\in s\triangle t$. The cosets of $H_{\omega\setminus\{k\}}$ containing
$s$ and $t$ are disjoint. The topology is therefore Hausdorff and is
nondiscrete since every $A\in\F$ is infinite.

\begin{lemma}\label{lem:color}
A single partition of $\fin{\omega}$ into countably many sets witnesses
$\omega$-resolvability of $\bg{\F}$ for every free filter $\F$ on $\omega$.
\end{lemma}
\begin{proof}
Fix a partition $(P_r)_{r\in\omega}$ of $\omega$ into infinite sets and put
\[
                     D_r=\{s\in\fin{\omega}: |s|\in P_r\}.
\]
Every coset $s+H_A$ contains a set of each size $m\ge |s|$. Choose
$m-|s|$ points from $A\setminus s$ and adjoin them to $s$. The resulting
set differs from $s$ by an element of $H_A$. Since each $P_r$ is
unbounded, each $D_r$ meets every basic open set.
\end{proof}

\begin{lemma}\label{lem:max}
Suppose $(F_n)$ is an expansive sequence in $\bg{\F}$. There are
strictly increasing indices $n_j$ for which the sets
\[
                    B_j=\{\max s:s\in F_{n_j}\}
\]
are well defined, finite, nonempty and pairwise disjoint. Every $A\in\F$
meets all but finitely many $B_j$.
\end{lemma}
\begin{proof}
Omit the term containing $\varnothing$, if any. For each remaining
index $n$, write $M_n=\{\max s:s\in F_n\}$. These sets can overlap.
For a fixed $k\in\omega$, however, the fiber of the maximum map is
\[
   \{s\in\fin{\omega}\setminus\{\varnothing\}:\max s=k\}
        =\{t\cup\{k\}:t\subseteq\{i\in\omega:i<k\}\}.
\]
It has $2^k$ elements. Since the $F_n$ are pairwise disjoint, at most
$2^k$ of the sets $M_n$ contain $k$.

Choose $n_0$ arbitrarily. After $n_0<\cdots<n_{j-1}$ have been chosen,
only finitely many $M_n$ meet the finite union $\bigcup_{i<j}M_{n_i}$.
Choose $n_j>n_{j-1}$ avoiding those indices. This gives the desired
disjoint sets $B_j=M_{n_j}$.

Now fix $A\in\F$. Since $H_A$ is open and $(F_n)$ is expansive,
$F_{n_j}$ meets $H_A$ for all sufficiently large $j$. Any $s$ in
that intersection is nonempty and contained in $A$, so
$\max s\in B_j\cap A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Extend the cofinite filter on $\omega$ to an ultrafilter $\U$.
By Lemma~\ref{lem:color}, $\bg{\U}$ is $\omega$-resolvable.
If it admitted an expansive sequence, Lemma~\ref{lem:max} would
give pairwise disjoint finite blocks $B_j$ meeting each member of
$\U$ eventually. Put
\[
                          E=\bigcup_{j\in\omega} B_{2j}.
\]
Exactly one of $E$ and $\omega\setminus E$ belongs to $\U$, yet
$E$ misses every odd block and $\omega\setminus E$ misses every
even block. This is a contradiction.
\end{proof}

\section{A criterion at the identity}\label{sec:criterion}

In a separable group we can pass from neighborhoods of the identity
to arbitrary nonempty open sets by taking finitely many translates
at each stage.

\begin{lemma}\label{lem:transfer}
A topological group $G$ admits an expansive sequence if and only if
$G$ is separable and there exist pairwise disjoint nonempty finite sets
$C_n\subseteq G\setminus\{e\}$ such that every neighborhood of $e$ meets
all but finitely many $C_n$.
\end{lemma}
\begin{proof}
For necessity take the union of an expansive sequence as the dense set
and omit the term containing $e$ from the sequence, if such a term occurs.

Conversely, enumerate a countable dense subset of $G$ as
$(g_i)_{i\in\omega}$, allowing repetitions, and set
$K_j=\{g_0,\ldots,g_j\}$. Recursively choose increasing indices $n_j$
and put $F_j=K_j C_{n_j}$, imposing the condition
\begin{equation}\label{eq:avoid}
                  C_{n_j}\cap K_j^{-1}\Bigl(\bigcup_{i<j}F_i\Bigr)
                  =\varnothing .
\end{equation}
At stage $j$ the forbidden set is finite, so it meets only finitely many
$C_n$. Condition~\eqref{eq:avoid} makes the $F_j$ pairwise disjoint.
Given a nonempty open set $U$, choose $g_i\in U$. For all large $j$ we
have $j\ge i$ and $C_{n_j}\cap g_i^{-1}U\ne\varnothing$. Thus $F_j$
meets $U$ for every such $j$.
\end{proof}

For an infinite set $I$, identify $\mathcal P(I)$ with $2^I$ by
characteristic functions and give $2^I$ the product topology.
A filter on $I$ is \emph{meager} if it is meager as a subset of $2^I$.
Talagrand's characterization \cite[Theorem~21(i)--(ii)]{Tal}
holds for every infinite set $I$.

\begin{proposition}[Talagrand]\label{prop:tal}
A free filter $\F$ on $I$ is meager if and only if there are pairwise
disjoint nonempty finite sets $B_j\subseteq I$, $j\in\omega$, such that
every $A\in\F$ meets all but finitely many $B_j$.
\end{proposition}
\begin{proof}
Given such sets, the filter is contained in the union over $m\in\omega$ of
\[
      \bigcap_{j\ge m}\{A\subseteq I:A\cap B_j\ne\varnothing\}.
\]
Each intersection is closed with empty interior. A basic cylinder
prescribes finitely many coordinates, so we may choose $j\ge m$ with
$B_j$ disjoint from them and prescribe zeros throughout $B_j$.

Conversely, cover $\F$ by an increasing sequence $(K_j)$ of closed
nowhere dense sets. Write $[p]$ for the cylinder specified by a finite
partial function $p:I\to\{0,1\}$. At stage $j$, let $D$ be the finite
union of the previously chosen blocks. We claim that some finite partial
function $p_j$ with domain disjoint from $D$ satisfies
$[p_j]\cap K_j=\varnothing$.

Start with the empty function $p$ and consider the finitely many
assignments $u:D\to\{0,1\}$ in turn. Since $K_j$ is nowhere dense,
we can extend $u\cup p$ to a finite partial function $q$ with
$[q]\cap K_j=\varnothing$. Replace $p$ by $q|_{I\setminus D}$.
This extends the previous $p$, so all earlier exclusions persist.
After the last assignment put $p_j=p$. Every point of $[p_j]$
restricts on $D$ to one of the assignments considered, so it lies
outside $K_j$. If necessary, assign a value at a fresh coordinate
to make $B_j=\operatorname{dom}p_j$ nonempty.

If $A\in\F$ missed infinitely many $B_j$, enlarge $A$ by adding the
points assigned value one by $p_j$ on each missed block. The enlarged
set belongs to $\F$ and agrees with $p_j$ on every such block by
disjointness. It lies outside $K_j$ for infinitely many $j$, contrary
to the increasing cover.
\end{proof}

\begin{theorem}\label{thm:general}
Let $G$ be a nondiscrete Hausdorff group with identity $e$. On
$I=G\setminus\{e\}$ let $\neigh$ be the filter generated by
$U\setminus\{e\}$ as $U$ runs over the neighborhoods of $e$. Then
$G$ admits an expansive sequence if and only if $G$ is separable and
$\neigh$ is meager in $2^I$.
\end{theorem}
\begin{proof}
Nondiscreteness makes $\neigh$ proper, and the Hausdorff property
ensures that it contains all cofinite subsets of $I$. The finite sets
in Proposition~\ref{prop:tal} for $\neigh$ are exactly those required
in Lemma~\ref{lem:transfer}.
\end{proof}

\section{Expansive sequences and convergent sequences in Boolean groups}

\begin{corollary}\label{cor:filter}
For every free filter $\F$ on $\omega$, the group $\bg{\F}$ admits an
expansive sequence if and only if $\F$ is meager in $2^\omega$.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:max} and Proposition~\ref{prop:tal} prove necessity.
Conversely, given blocks $B_j$ for $\F$ as in Proposition~\ref{prop:tal},
put $C_j=\{\{b\}:b\in B_j\}$. Then $C_j\cap H_A\ne\varnothing$ exactly
when $B_j\cap A\ne\varnothing$. The group is countable, so
Lemma~\ref{lem:transfer} applies.
\end{proof}

Corollary~\ref{cor:filter} also follows from Theorem~\ref{thm:general}
and Talagrand's result on images of filters under finite-to-one
surjections \cite[Proposition~25(i)]{Tal}. The map
$\theta:\bg{\F}\setminus\{\varnothing\}\to\omega$ given by
$\theta(s)=\max s$ has $2^k$ points over each $k\in\omega$ and satisfies
\[
             \theta(H_A\setminus\{\varnothing\})=A
             \qquad(A\in\F).
\]
Hence $\theta(\mathcal N_0^*)=\F$. By Talagrand's proposition,
$\mathcal N_0^*$ is meager if and only if $\F$ is meager.

If distinct points $x_n$ converge to $e$, we may omit $e$ if it
occurs. The singletons $\{x_n\}$ then satisfy the local condition in
Lemma~\ref{lem:transfer}. For $\bg{\F}$ such a sequence exists
precisely when $\F$ has an
\emph{infinite pseudointersection}, that is, an infinite
$P\subseteq\omega$ with $P\setminus A$ finite for every $A\in\F$.

\begin{proposition}\label{prop:pseudo}
The group $\bg{\F}$ contains a convergent sequence which is not eventually
constant if and only if $\F$ has an infinite pseudointersection.
\end{proposition}
\begin{proof}
If $P=\{b_0,b_1,\ldots\}$ is such a pseudointersection, enumerated
without repetitions, then the singletons $\{b_n\}$ converge to
$\varnothing$ by \eqref{eq:base}.

Conversely, translate the limit to $\varnothing$ and pass to a
subsequence of nonempty sets $s_n$. Choose $b_n\in s_n$. For each
$A\in\F$ we have $s_n\subseteq A$ eventually, so $P=\{b_n:n\in\omega\}$
satisfies $|P\setminus A|<\infty$. If $P$ were finite then
$\omega\setminus P$ would belong to $\F$, forcing $b_n\notin P$
eventually. Thus $P$ is infinite.
\end{proof}

The finite blocks in Proposition~\ref{prop:tal} cannot always be
chosen to be singletons.

\begin{example}
There is a countable Hausdorff Boolean group $G$ that admits an
expansive sequence. Every convergent sequence of points in $G$ is
eventually constant.
\end{example}
\begin{proof}
Identify $\omega$ with $\omega\times\omega$. For $A\subseteq\omega\times\omega$
write $A_i=\{j:(i,j)\in A\}$ and consider the free filter
\[
       \F=\{A:A_i\text{ is cofinite for all but finitely many }i\}.
\]
The disjoint finite sets $B_j=\{(i,j):0\le i\le j\}$ meet each $A\in\F$
eventually. Indeed, fix an $i$ with $A_i$ cofinite. For all large $j$
we have $j\ge i$ and $j\in A_i$. By Proposition~\ref{prop:tal} and
Corollary~\ref{cor:filter}, $\bg{\F}$ admits an expansive sequence.

Suppose $P$ were an infinite pseudointersection. The complement of
each row belongs to $\F$, so $P$ meets every row in a finite set.
But then $(\omega\times\omega)\setminus P$ also belongs to $\F$,
a contradiction. Proposition~\ref{prop:pseudo} finishes the proof.
\end{proof}


\begin{thebibliography}{9}
\raggedright
\bibitem{BBM}
A.~Bella, M.~Bonanzinga and M.~Matveev, Variations of selective
separability, \emph{Topology Appl.} \textbf{156} (2009), 1241--1252.
\href{https://doi.org/10.1016/j.topol.2008.12.029}{doi:10.1016/j.topol.2008.12.029}.

\bibitem{KN}
E.~I. Khukhro and V.~D. Mazurov (eds.),
\emph{Unsolved Problems in Group Theory. The Kourovka Notebook},
no.~21, Sobolev Institute of Mathematics, Novosibirsk, 2026,
Problems~15.80 and~21.107, pp.~97 and~201.
\href{https://arxiv.org/abs/1401.0300v52}{arXiv:1401.0300v52}.

\bibitem{Sip}
O.~V. Sipacheva, Free Boolean topological groups,
\emph{Axioms} \textbf{4} (2015), 492--517.
\href{https://doi.org/10.3390/axioms4040492}{doi:10.3390/axioms4040492}.

\bibitem{Tal}
M.~Talagrand, Compacts de fonctions mesurables et filtres non mesurables,
\emph{Studia Math.} \textbf{67} (1980), 13--43.
\href{https://doi.org/10.4064/sm-67-1-13-43}{doi:10.4064/sm-67-1-13-43}.
\end{thebibliography}
\end{document}